\documentclass[10pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{example}[theorem]{Example}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Ann}{Ann}
\newcommand{\len}{\ell}
\title{Parabolic translates and the limits of graph-cut data}
\author{Lucas Duchet-Annez}
\address{ORCID: \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\date{21 December 2026}
\begin{document}
\begin{abstract}
Let a parabolic endomorphism of a two-variable formal local ring fix
one parameter and act semilinearly on the coefficients. Under fixed-field
and additive hypotheses, a series of axis orders $a,c$ and its first
$a$ translates cut out a scheme of length at most $2ac$. We refine
the estimate by the individual branch valuations and show that the
number of iterates is optimal. On certain quadratic graph cuts,
divisibility permits cancellation of the clearing factor before
iteration. This gives invariant annihilators and bounds for the
restricted defect. Conversely we construct symplectic monads of unbounded ambient length whose complexes agree on each bounded graph union, even with separate comparisons on the parameter charts.
\end{abstract}
\maketitle
\tableofcontents
\section{Setup and statements}
Let $k$ be a characteristic-zero field and $R=k[[u,v]]$. Consider a
continuous endomorphism $\sigma$ of $R$ fixing $v$, with
\[
 \sigma(u)=u+\gamma u^2+O(u^3)\in k[[u]],\qquad \sigma(k)\subset k[[u]],
 \quad \gamma\in k^\times .
\]
Write $\theta:k\to k$ for the residue endomorphism. Suppose that
every element of $k^\theta$ is fixed by $\sigma$, that
$\gamma\in k^\theta$, and that $(\theta-1)k\cap k^\theta=0$.
In particular the hypotheses hold for a substitution with
constant coefficients and residue action the identity.
The inverse of $\theta$ is not assumed to exist.

For $f\in R$ suppose $a=\ord_u f(u,0)$ and $c=\ord_v f(0,v)$
are finite and positive. Write $\rho_1,\ldots,\rho_a$ for the
positive $v$-orders of the roots of its Weierstrass polynomial in
$u$, counted with multiplicity. We prove
\[
 \len R/(f,\sigma f,\ldots,\sigma^a f)
 \ \le\ 2\sum_{i,j=1}^a\min(\rho_i,\rho_j)
 \ \le\ 2ac.                                           \tag{1}
\]
The rightmost bound uses only the axis orders. The leftmost estimate
also reflects how the branches approach the fixed axis.
Section~\ref{graphs} explains why this can bound an actual graph
quotient but cannot by itself control a defect in four variables.

Formal extensions of Arnold's local intersection theorem by
Seigal--Yakovenko \cite[Theorem~1]{SY}, Binyamini \cite{Binyamini},
and Rib\'on \cite{Ribon} concern the finite values of
\emph{pairwise} intersection multiplicity when one germ moves
through a group orbit. Such multiplicities can be infinite for
one or several initial iterates in our setting. Here the object
bounded is the colength of the ideal of a specified initial segment
of the orbit. Our estimate is explicit in the two axis orders, and
the residue injection need not be onto.

For local intersection estimates in
global polynomial dynamics on $\mathbf P^1\times\mathbf P^1$,
see Saleh--Yap \cite{SalehYap}. The cohomological application
below concerns a marked graph with a divisible comparison.
It does not replace the semilinear cyclicity and boundary tests
on punctured cuts in \cite{Cuts}.

\section{Proof of the finite intersection bound}
By Weierstrass preparation and the formal Newton--Puiseux theorem
\cite{Wall}, the polynomial splits over
$\bar k[[v^{1/N}]]$ for some positive integer $N$, with roots $r_i$
of orders $\rho_i$. The constant term gives $\sum_i\rho_i=c$.
Fix an extension $\bar\theta:\bar k\to\bar k$ of $\theta$. By
simple-root lifting there is a compatible extension of
$\sigma|_k:k\to k[[u]]$ to $\bar k\to\bar k[[u]]$ with this
residue. Indeed for any algebraic coefficient lift the specified
simple root of its minimal polynomial after applying $\sigma$ to
the coefficients; uniqueness respects addition and multiplication.
We extend $\sigma$ to the series in question by fixing $v^{1/N}$.

\begin{theorem}
Under the assumptions in Section~1, inequality {\rm(1)} holds.
\end{theorem}
\begin{proof}
Fix a root $r$ of order $\rho$ and a branch indexed by $i$. Call
$j\ge0$ a match if
\[
 \ord_v\bigl((\sigma^j u-\sigma^j r_i)|_{u=r}\bigr)>2\rho .
\]
A match implies $\rho_i=\rho$ and $\bar\theta^j A_i=A_r$, where
$A_i,A_r$ are the leading coefficients. If $j<l$ are both matches,
injectivity shows $\bar\theta^{l-j}A_i=A_i$.

We justify that no positive $u$-terms arise when iterating the
coefficient $A_i$. If $P$ is its monic minimal polynomial over
$k$, then $\theta^{l-j}P=P$ by comparing monic polynomials of
the same degree at $A_i$. Every intermediate translate of $P$
is irreducible: a nontrivial factorization would remain such after
applying the remaining iterates to return to $P$. The product
of the distinct translates is therefore separable and has
$\theta$-fixed coefficients. These coefficients lift constantly,
so simple-root uniqueness makes $\sigma$ constant on each of
the corresponding roots.

Put $b_i=[v^0]r_i^{-1}$ and $b_r=[v^0]r^{-1}$.
Taking reciprocals at a match gives
\[
 b_r-j\gamma=\bar\theta^j b_i .
\]
Indeed $\sigma^j u=u+j\gamma u^2+O(u^3)$, while the leading
coefficient of $r_i^{-1}$ lifts constantly when there are two
matches. For all other Laurent coefficients of negative order,
a positive power of $u$ costs at least $\rho$ on evaluation and
hence cannot contribute at degree zero. The reciprocals at a
match differ by an element of strictly positive $v$-order.
Applying the formula at both times and using injectivity yields
$\bar\theta^d b_i=b_i-d\gamma$, where $d=l-j$.
If $Q$ is the monic minimal polynomial of $b_i$, then
$\theta^d Q(X)=Q(X+d\gamma)$: the two monic polynomials have the
same degree and the right translate is the minimal polynomial
of $b_i-d\gamma$. Thus the mean $b\in k$ of the roots of $Q$
satisfies $\theta^d b=b-d\gamma$. Summing $b,\theta b,\ldots,
\theta^{d-1}b$ produces a nonzero fixed additive difference,
a contradiction. Hence each index matches at most once.

Among $0,\ldots,a$ there is consequently a time with no match.
It is positive because $r$ matches itself at zero. At that time
each factor has order at most $2\min(\rho,\rho_i)$: unequal
orders give the smaller order directly, and equal orders use
the definition of a match. The Weierstrass unit remains a unit.
Thus for each root $r$ the minimum over positive times at most $a$
of the evaluation order of $\sigma^j f$ is at most
$2\sum_i\min(\rho,\rho_i)$.

Choose a $k$-linear combination $g$ of these positive translates
attaining the minimum at every root. Failure to attain it
excludes only finitely many proper linear subspaces over the
infinite field $k$. The determinant of multiplication by $g$ on
$R/(f)$, a free $k[[v]]$-module of rank $a$, is the product of
the evaluations with multiplicity. This follows by triangularizing
on each root factor after scalar extension, including repeated
roots. Its nonzero determinant gives the length of $R/(f,g)$ by
Smith normal form. Since $(f,g)$ is contained in the ideal of
all the indicated translates, summing the bounds proves (1).
\end{proof}

\section{Sharpness and loss of information}
\begin{example}[Optimal number of iterates]
Take constant coefficients and $\sigma(u)=u/(1-\gamma u)$.
Let $F_i=u-(1-i\gamma u)v$ for integers $i$. Up to a unit,
$\sigma F_i=F_{i+1}$. If $f=\prod_{i=0}^{a-1}F_i$, its two
axis orders are both $a$. The equations $f,\sigma f,\ldots,
\sigma^{a-1}f$ all have the factor $F_{a-1}$, so their quotient
has infinite length. The first $a$ positive iterates are
therefore necessary in general.
\end{example}
\begin{example}[Sharp constant and unbounded terminal length]
For $f=u-v^c$ and the same substitution, reducing $\sigma f$
modulo $f$ gives a unit times $v^{2c}$. Thus the bound $2ac$ is
attained for $a=1$, at arbitrary $c$. On the other hand
$\len R/(f,(u^2v^2)^j)=2j(c+1)$ for every positive integer $j$,
by substituting $u=v^c$. Finiteness of the intersection of
translates does not imply a bound for these quotients without
an additional ideal containment.
\end{example}

\section{Cancellation on a fixed quadratic graph}\label{graphs}
Let $S=k[[x,y,u,v]]$ and let $\mathcal E$ be a vector bundle
on the punctured spectrum of $S$. Suppose its first and second
cohomologies are finite length and identified, as $S$-modules,
with $A$ and $A^\vee=\operatorname{Hom}_k(A,k)$ respectively.
Let $h\in k[[x]]$ and $w=v-x^2h$. Let a flat local endomorphism
of $S$ fix $w$ and send $y$ to a unit multiple of itself.
Assume its induced actions on $S/(w)$ and on $S/(w,y)$ are flat,
and the action on the latter, identified with $k[[u,x]]$, satisfies
the assumptions of Section~1 with $x$ in place of $v$.

Assume that on $D(x)$ there are inverse comparisons between the
pullback bundle and the original. On $D(y)$ and $D(u)$ assume
$x^4$ times each comparison extends and has entries in
$(x^4,v^2)$ in regular frames for the corresponding bundles.
These are chart hypotheses, not identities on cohomology alone.

\begin{proposition}
Write $M$ for the first cohomology of the restricted bundle on the
punctured graph $w=0$, $B=A/wA$, and $J=\Ann_{k[[x,u]]}(M/yM)$.
Then $(\sigma J)=J$ as ideals. If $F\in\Ann_{S/(w)}B$ reduces
modulo $y$ to $f$ of finite positive $u$- and $x$-axis orders
$a,c$, respectively, then
\[
             \len k[[x,u]]/J\le 8ac .
\]
The bound is $2ac$ when $f$ itself is known to belong to $J$.
\end{proposition}
\begin{proof}
On the graph $v^2=x^4h^2$. Both extended maps are therefore
divisible by $x^4$ there. Regularity of $x$ on the graph makes
division unique, so the quotients agree on overlaps and are inverse:
their compositions are the identity on the dense open $D(x)$,
and the bundles are locally free. Thus one has an actual
comparison on the punctured graph, before any iteration.
Flat base change in the punctured \v Cech complex gives
$\sigma^*M\simeq M$. The same holds for $M/yM$ on the last cut.
For a finite module, flat base change commutes with the
annihilator, by expressing it as the kernel of evaluation on a
finite generating set. Hence the extended pullback ideal is $J$.

The restriction sequence for $w$ gives
$0\to B\to M\to A^\vee[w]\to0$.
The last term identifies with $B^\vee$. Consequently $F^2$
annihilates $M$ even if the comparison does not preserve $B$.
The ideal $J$ contains $f^2$ and all its iterates, and (1)
applied with orders $2a,2c$ gives the bound. Applying (1) to
$f$ instead proves the improved assertion.
\end{proof}

If $M$ is additionally free as a module over $k[y]/(y^d)$
and cyclic over $S/(w)$, then $M/yM$ is cyclic and
$2\len B=d\,\len k[[x,u]]/J$. In this case the proposition
gives $\len B\le 4acd$. No bound on $d$ from the opposite cut
is used. The module $S/(x,y,u,v^N)$, for example, has length
$N$ and every indicated graph quotient has length one.
This last example concerns length recovery only; it is not
asserted to come from a bundle with a comparison.

\section{Bounded graph unions do not determine the ambient length}
The previous bound controls one quotient at a time. Even
simultaneously retaining the entire complex on any bounded graph
union does not give a bound for the ambient length.

\begin{theorem}\label{union}
Set $S=k[[x,y,u,v]]$ and fix $L\ge1$. There are volume
monads whose middle bundles on the puncture have first cohomology length
$36N$, for arbitrarily large $N$, whose restrictions are
symplectically isomorphic on every graph union
\[
  WZ=0,\qquad
  W=\prod_{i=1}^{s}(v-x^2h_i(x)),\qquad
  Z=\prod_{j=1}^{t}(u-y^2k_j(y)),\qquad s,t\le L.
\]
Repeated factors are allowed, and one isomorphism works on each
whole union. One can include both coordinate doubles as well,
by taking $N\ge L+4$. No compatibility as the size of the union
goes to infinity is asserted.
\end{theorem}

\begin{proof}
Put $X=x^3$, $Y=y^3$, $f=u^2+v^2$, $g_N=(uv)^N$.
Let $D_N=(X,Y,f,g_N)$ and equip $S^4$ with the alternating matrix
$J$ having two standard blocks $\left(\begin{smallmatrix}0&1\\-1&0
\end{smallmatrix}\right)$. Use the complex
$S\xrightarrow{JD_N^t}S^4\xrightarrow{D_N}S$. The two arrows
compose to zero. The four generators form a regular sequence:
after reduction by $X,Y$, this follows from $u,v$ being
nonzerodivisors individually modulo $f$ in the row ring.
Off the closed point the outer maps split locally and the
middle cohomology is a determinant-trivial rank-two bundle
$\mathcal E_N$ with the induced alternating form.
The two short exact sequences of the monad and
$H^1(\mathcal O)=H^2(\mathcal O)=0$ on the punctured regular
fourfold give $H^1(\mathcal E_N)\cong S/(X,Y,f,g_N)$.
Each of $u,v$ has intersection multiplicity two with $f$;
additivity for the product gives length $9(2N+2N)=36N$.

Suppose first $s,t>0$. Modulo the monic polynomial $W$,
$v^N$ is divisible by $x^{2(N-s+1)}$ for $N\ge s$. Indeed in
the reduction to powers $v^j$, $j<s$, the coefficient of $v^j$
is divisible by $x^{2(N-j)}$: assign degree one to $v$ and
to each root $x^2h_i$, so the remainder coefficient has degree
$N-j$ in the roots. Equivalently this follows by induction from
the elementary symmetric coefficients of $W$. Therefore for
$N\ge L+2$ one has $v^N=Wc+X^2d$. Reversing the calculation
gives $u^N=Ze+Y^2l$. Multiplying and passing modulo $WZ$,
we obtain $g_N=X^2a+Y^2b$. The same conclusion holds when
one list is empty by using just the other monic division.

In the standard basis $e_1,\ldots,e_4$, replace columns two
and four of the identity by
\[
        e_2-aXe_3+af e_1,\qquad e_4-aXe_1 .
\]
This change is symplectic: the cross pairing between the
changed columns is $aX-aX=0$, and the two standard pairings
stay equal to one. Right multiplication by this matrix changes
the last entry of $D_N$ to $g_N-aX^2$ and leaves the other
entries unchanged. Next replace columns one and four of the
identity by $e_1+bYe_3-bf e_2$ and $e_4-bYe_2$. The same
pairing test applies, and the last entry becomes zero.
These changes identify the complex with the fixed row
$(X,Y,f,0)$ and its symplectic transpose over $S/(WZ)$.
They use regular matrices there and respect intersection
restrictions within that union. To include the doubles,
replace $W,Z$ by $v^2W,u^2Z$ and use the same argument with two
additional zero roots in each orientation.
\end{proof}

The threshold is uniform in the slopes, not uniform in the number
of cuts for a fixed $N$. For example, on a forward union with
$s\ge2N+2$, $W$ annihilates $S/(X,Y,f,g_N)$: there
$v^{2N+1}=0$, and every term with two or more roots vanishes
modulo $x^3$. Thus a sufficiently large graph union can recover
the full quotient via restriction of the defect module. Theorem
\ref{union} does not give isomorphisms of the ambient modules.
It is also distinct from finite determinacy of a fixed presentation,
as studied by Belitskii--Kerner \cite{BK}: the monads here vary
with the allowed number of cut factors, and the data are their
restrictions, not an unrestricted jet at the closed point.

\begin{proposition}[Separate chart comparisons]
The same construction with $X=x^4,Y=y^4$ has length $64N$.
For any bounded number of graph factors its restricted symplectic
complexes agree for all sufficiently large $N$, as above.
They also admit compatible identifications with a fixed comparison
on each of the two graph parameter charts separately.
\end{proposition}
\begin{proof}
On the forward chart $v=x^2z$ the first shear applies with
$a=x^{2N-8}u^Nz^N$ for $N\ge4$. Hence all these complexes
identify with the zero-terminal row $D_0=(X,Y,f,0)$ over the
entire parameter chart. For a graph-preserving forward substitution
fix $x,z$, send $y$ to $\beta y$ for a unit $\beta$, and send
$u$ to $h_0u$ modulo $(Y)$ with $h_0=(1-\gamma u)^{-1}$.
Then $\sigma D_0=(X,\beta^4Y,h_0^2f+XA+YB,0)$ for regular
$A,B$: the difference between $f$ evaluated at $h_0u$ and
$h_0^2f$ is a multiple of $v^2=Xz^2$.

Let $b=B/\beta^4$. The regular change with columns
\[
 e_1-b e_4,\quad e_2+A e_4,\quad
 e_3-A e_1-b e_2,\quad e_4
\]
is symplectic by checking the two standard and four cross pairings.
It removes $XA+YB$ from the third entry. The symplectic diagonal
with entries $\beta^2,\beta^{-2},\beta^2/h_0^2,h_0^2/\beta^2$
takes the resulting row to $\beta^2D_0$. Reciprocal scalar
changes on the outer two modules give a chain comparison.
Transport it by the shear and its pulled-back source.
All operations specialize on the forward chart and are regular
with regular inverses. The reverse chart is obtained by interchanging
the slots, with a sign on the first symplectic block to preserve
its pairing. This uses no equation relating the two chart comparisons.
\end{proof}
\section*{Scope and provenance}
The finite-iterate estimate does not require the graph hypotheses.
The graph application requires an actual punctured comparison with
the specified entry divisibility. Cleared products on defect
modules are not a substitute for that hypothesis. None of these results
constructs mixed-prime transport. This manuscript draws on the
author's working notes. ChatGPT assisted in drafting, comparing
proofs, and screening related work. No proof depends on code.

\end{document}